\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{enumitem}
\definecolor{ink}{HTML}{184D63}
\definecolor{redc}{HTML}{B4472E}
\definecolor{bluec}{HTML}{CFE0E8}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={An interface of the critical three-state Potts model with fixed and free boundary arcs},pdfauthor={Yan Ru Pei},pdfkeywords={Potts model, fuzzy Potts model, spin interface, Schramm-Loewner evolution, free boundary conditions}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\SLE}{\mathrm{SLE}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\red}{\mathsf R}
\newcommand{\blue}{\mathsf B}
\newcommand{\rR}{\rho_{\red}}
\newcommand{\rB}{\rho_{\blue}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt}
\title{\bfseries An interface of the critical three-state Potts model\\ with fixed and free boundary arcs}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25576917}}
\begin{document}
\maketitle
\begin{abstract}
We consider the critical three-state Potts model on the square lattice in a bounded Jordan domain. One spin value is fixed on a boundary arc, and the rest of the boundary is free. We show that the interface between the clusters attached to the fixed arc and the other two spin values converges to \(\SLE_\kappa(\rho)\) with \(\kappa=10/3\) and \(\rho=-1\). The same proof gives \(\SLE_\kappa(3\kappa/2-6)\) for the critical fuzzy Potts model with one fixed spin and any real \(2\le q<4\). For the Ising model this is known. The proof starts from a theorem of K\"ohler-Schindler and Lehmkuehler for free boundary conditions on the whole boundary, which assumes that the loops of the random-cluster model converge. For \(q\neq2\) we know this only from a theorem on the loops in the whole plane in a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take the theorem as given. We explore one interface of the free model close to the fixed arc. What is left is a model with one fixed arc in a slightly different domain, and the model in the given domain lies between two such models by monotonicity.
\end{abstract}

\section{Introduction}

\subsection{Result}

The interfaces of the critical Ising model converge to variants of \(\SLE_3\) for several boundary conditions \cite{CDHKS,HK,Iz}. For the three-state Potts model the predicted value is \(\kappa=10/3\). Gamsa and Cardy \cite{GC} tested it numerically for the boundary conditions ``spin 1'' on one arc and ``spin 2 or 3'' on the other. Here we consider ``spin 1'' on one arc and free boundary conditions on the other.

\paragraph{The model.} On a finite graph \(G=(V,E)\) the critical \(q\)-state Potts model of the square lattice gives a configuration \(s\in\{1,\dots,q\}^V\) a weight \((1-p)^{m(s)}\), where \(m(s)\) is the number of edges whose ends have different spins and \(p=\sqrt q/(1+\sqrt q)\). We call a vertex red if its spin is \(1\) and blue otherwise. The law of the colours makes sense for all real \(q\ge1\), see \eqref{eq:model}. It is the \emph{fuzzy Potts model} with red probability \(1/q\).

\paragraph{Domains.} The \emph{discrete domain} with boundary loop \(\lambda\), a simple loop of edges in \(\varepsilon\Z^2\), is the graph of all edges enclosed by \(\lambda\), the edges of \(\lambda\) included. Discrete domains \(D_n\subset\varepsilon_n\Z^2\) with boundary loops \(\lambda_n\) \emph{converge to} the bounded Jordan domain \(D\) if \(\varepsilon_n\to0\) and \(\lambda_n\to\partial D\) uniformly up to reparametrization. Let \(x\ne y\) be points of \(\partial D\), and let \(x_n,y_n\in\lambda_n\) be vertices with \(x_n\to x\), \(y_n\to y\). Let \(L\) be the counterclockwise arc of \(\partial D\) from \(x\) to \(y\), and \(F\) the arc from \(y\) to \(x\). The arcs \(L_n,F_n\) of \(\lambda_n\) are defined in the same way with \(x_n,y_n\), where the end points belong to \(L_n\) and not to \(F_n\).

\paragraph{The interface.} Fix the colour red at all vertices of \(L_n\) and leave the other vertices free. The interface \(\gamma_n\) is a simple curve from \(y_n\) to \(x_n\) which follows \(F_n\), except that it goes around the blue clusters which touch \(F_n\). It has these clusters on its right and the red clusters attached to \(L_n\) on its left. The precise definition is in Section~\ref{sec:curves}. Curves are compared by the uniform distance up to reparametrization, which we denote by \(d\).

For \(q\ne2\) the following theorem rests on Theorem~1.1(ii) of the preprint \cite{OAI}, whose proof is disputed, see Section~\ref{sec:status}.

\begin{theorem}[for \(q\ne2\) see Section~\ref{sec:status}]\label{th:main}
Let \(2\le q<4\), and set
\[
\kappa=\frac4\pi\arccos\Bigl(-\frac{\sqrt q}2\Bigr)\in[3,4),\qquad \rho=\frac{3\kappa}2-6\in\bigl[-\tfrac32,0\bigr).
\]
Then \(\gamma_n\) converges in law to \(\SLE_\kappa(\rho)\) in \(D\) from \(y\) to \(x\), with one force point at \(y\) on the side of \(F\). In particular, for the critical three-state Potts model with spin \(1\) fixed on \(L_n\) and free boundary conditions on \(F_n\), the limit is \(\SLE_{10/3}(-1)\).
\end{theorem}

For \(q=2\) the limit is \(\SLE_3(-\frac32)\). This belongs to the results of Hongler and Kyt\"ol\"a \cite{HK} and Izyurov \cite{Iz}, which allow plus, minus and free arcs. We do not know of an earlier proof for other values of \(q\).

Two comparisons support the value of \(\rho\). In conformal field theory the point between the two arcs carries the weight \(h=(\rho+2)(\rho+6-\kappa)/(4\kappa)\), which here equals \((3\kappa-8)/16\). This is \(\frac1{16}\) for \(q=2\) and \(\frac18\) for \(q=3\), the known weights for a change from a fixed to a free boundary \cite{Cardy,AOS}. In the half-plane, and so in domains with smooth boundary, the limiting curve meets the free arc in a set of dimension \(1-\frac1\kappa(\rho+2)(\rho+4-\frac\kappa2)\) \cite[Theorem~1.6]{MW}, which is \(\frac56\) for \(q=2\) and \(\frac35\) for \(q=3\).

\subsection{Status of the input}\label{sec:status}

K\"ohler-Schindler and Lehmkuehler \cite{KSL} determine the limits of the interfaces of the fuzzy Potts model with free boundary conditions on the whole boundary. They assume that the loops of the critical random-cluster model with free boundary conditions in Jordan domains converge to a nested conformal loop ensemble (their Conjecture~2.8). For \(q=2\) this is known by \cite{Smi10,KS19,KS16}. For \(1\le q<4\) it is proved in \cite{Jordan} from Theorem~1.1(ii) of the preprint \cite{OAI}, on the loops in the whole plane. Neither \cite{Jordan} nor \cite{OAI} has been refereed. We take the theorem as given. Our own AI-assisted check of its proof, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the theorem. The main ones are described in \cite[Section~1.1]{Jordan}.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and for \(q\ne2\) the results of the present paper depend on it. Our check does not replace peer review.

\subsection{Idea of the proof and remarks}

Consider the free model in a domain, and explore all blue clusters which touch a boundary arc \(J\) close to \(L\). The explored set is bounded by red vertices. A red vertex has the fixed spin \(1\), so in the rest of the domain we see the model with spin \(1\) fixed on the new part of the boundary, and free boundary conditions elsewhere. The new part is random. But with positive probability it is as close to \(L\) as we want, and either inside or outside \(D\), if the domain is chosen accordingly. By \cite{KSL} we know the joint limit of the curve which bounds the explored set and of the next interface. In the continuum this next interface is the continuation of a branching \(\SLE\) of Miller, Sheffield and Werner \cite{MSW1,MSW2}. Its law is \(\SLE_\kappa(\rho)\) without a force point on the side of the explored curve.

The set of red vertices satisfies the FKG lattice condition. So the model in \(D_n\) lies between the two explored models, and its interface lies between two curves whose limits have the same law.

\begin{enumerate}[label=(\roman*)]
\item The argument needs that one spin is fixed. If we fix ``spin 2 or 3'' on \(L\), then spins \(2\) and \(3\) in the rest of the domain interact through the explored set. Here one expects \(\SLE_\kappa(-\kappa/2)\), with weight \(\frac1{40}\) for \(q=3\).
\item For the same reason we do not obtain the limit for ``spin 1'' against ``spin 2 or 3'', where one expects \(\SLE_{10/3}\) \cite{GC}.
\item If spin \(1\) is fixed on the whole boundary, the interfaces should converge to a nested \(\CLE_\kappa\), see \cite[Remark~4.6]{KSL}.
\item We use \(q\ge2\) only for the monotonicity (Lemma~\ref{le:mono}). Proposition~\ref{pr:free} also holds for \(1<q<2\).
\end{enumerate}

\section{The model, the curves and the inputs}\label{sec:inputs}

\subsection{The fuzzy Potts model}

Let \(q\ge1\) be real and \(p=\sqrt q/(1+\sqrt q)\). For a finite graph \(H\) and \(s\ge0\) let
\[
Z_s(H)=\sum_{\omega\subset E(H)}p^{|\omega|}(1-p)^{|E(H)\setminus\omega|}s^{k(\omega)},
\]
where \(k(\omega)\) is the number of clusters, isolated vertices included. For \(\sigma\in\{\red,\blue\}^V\) with set \(T\) of blue vertices let
\begin{equation}\label{eq:model}
\mu_G(\sigma)\ \propto\ (1-p)^{e(\red,\blue)}\,Z_{q-1}(G[T]),
\end{equation}
where \(e(\red,\blue)\) is the number of edges with ends of different colours and \(G[T]\) the induced graph. If we colour the clusters of the critical random-cluster model on \(G\) with weight \(q\) and free boundary conditions independently, red with probability \(1/q\) and blue otherwise, the colours have the law \(\mu_G\): a red cluster has weight \(q\cdot\frac1q=1\), a blue one has weight \(q-1\), and \(Z_1=1\). For integer \(q\) we have \(Z_{q-1}(G[T])=\sum_s(1-p)^{m(s)}\), with the sum over the configurations \(s\) on \(T\) with \(q-1\) spin values. So \(\mu_G\) is the law of the colours in the Potts model.

For \(A\subset V\) let \(\mu_G^A=\mu_G(\,\cdot\mid\sigma=\red\text{ on }A)\). In Theorem~\ref{th:main} the colours have the law \(\mu_{D_n}^{L_n}\).

\subsection{Curves}\label{sec:curves}

We use the conventions of \cite[Section~2.4]{KSL}. Let \(G\) be a discrete domain in \(\varepsilon\Z^2\) with boundary loop \(\lambda\). The tile of a vertex \(v\) is the square of side \(\varepsilon\) centred at \(v\), together with squares of side \(\varepsilon/2\) centred at its four corners. Let \(O\) be the union of the tiles of the blue vertices, intersected with the closed region bounded by \(\lambda\). So blue vertices are also joined diagonally, across a common face inside \(\lambda\). Different components of \(O\) have positive distance. For a set \(M\) of boundary vertices let \(\cQ(M)\) be the union of the components of \(O\) which contain a vertex of \(M\).

For distinct boundary vertices \(u,v\) the curve \(\gamma^{u,v}\) goes from \(u\) to \(v\). It follows the counterclockwise arc \([u,v]\) of \(\lambda\), except that it follows the boundary of \(O\) clockwise whenever it hits it. It has \([u,v]\) and \(\cQ([u,v])\) on its right. We say that a point inside \(\lambda\) and not on the curve is \emph{left} or \emph{right} of \(\gamma^{u,v}\) according to whether the loop formed by \(\gamma^{u,v}\) and the counterclockwise arc \([v,u]\) has winding number \(1\) or \(0\) around it. By definition of the curve we have:
\begin{equation}\label{eq:left}
\begin{minipage}{.86\textwidth}
\(z\) is left of \(\gamma^{u,v}\) if and only if \(z\) can be joined to the open arc \((v,u)\) by a path inside \(\lambda\) which meets neither \([u,v]\) nor \(\cQ([u,v])\).
\end{minipage}
\end{equation}
The interface of Theorem~\ref{th:main} is \(\gamma_n=\gamma^{y_n,x_n}\) for \(\sigma\sim\mu_{D_n}^{L_n}\).

\subsection{Inputs}

For \(\kappa<4\) and weights \(\rho_i>-2\) we use the process \(\SLE_\kappa(\rho_1;\rho_2)\) from \(u\) to \(v\) in a Jordan domain, with force points immediately to the left and right of \(u\), and versions with more force points \cite{MS1,MW}. It is a simple curve. Let
\begin{equation}\label{eq:weights}
\rR=\frac{3\kappa}2-6=\rho,\qquad \rB=-\frac\kappa2,\qquad \rR+\rB=\kappa-6.
\end{equation}

\begin{proposition}[{\cite[Theorem~4.1]{KSL}, \cite{MSW1,MSW2}}]\label{pr:free}
Let \(1<q<4\), let \(D_n\) converge to \(D\), let \(\sigma\sim\mu_{D_n}\), and let \(a_n,b_n,c_n\in\lambda_n\) converge to distinct points \(a,b,c\in\partial D\). Then \((\gamma^{a_n,b_n},\gamma^{a_n,c_n})\) converges in law to a pair \((\gamma^{a,b},\gamma^{a,c})\) of simple curves with the following properties. The curve \(\gamma^{a,b}\) is an \(\SLE_\kappa(\rB;\rR)\) in \(D\) from \(a\) to \(b\), and \(\gamma^{a,c}\) is an \(\SLE_\kappa(\rB;\rR)\) from \(a\) to \(c\). They agree up to the first time when \(b\) and \(c\) are separated, and after that they are conditionally independent.
\end{proposition}

This is where the convergence of the random-cluster loops is used. In \cite{KSL} the convergence is in probability, in one coupling for all pairs of points, so it is joint. The limits are the interfaces of a boundary conformal loop ensemble, which by definition are the branches of a branching \(\SLE\) \cite[Section~7.1]{MSW1}. In \cite[(2.1)]{KSL}, with red probability \(r=1/q\),
\[
\rR+2=\frac2\pi\arctan\frac{\sin(\pi\kappa/2)}{1+\cos(\pi\kappa/2)-\frac q{q-1}}\in(0,\kappa-2),
\]
with the branch of \(\arctan\) given by the last condition. For \(q=3\) the denominator is \(0\) and the arctangent is \(\frac\pi2\), which gives \(\rR=-1\). For \(q\ne3\) let \(t=\pi\kappa/4\). As \(q=4\cos^2t\), the argument equals \(\tan t\,\frac{3-\tan^2t}{1-3\tan^2t}=\tan3t\), and \(3t-2\pi\in(0,\pi)\). So \(\rR+2=\frac2\pi(3t-2\pi)=\frac{3\kappa}2-4\), as in \eqref{eq:weights}. The weight \(\rR\) is on the right: if almost all clusters are red, then \(\gamma^{a,b}\) stays close to the arc on its right, and \(\rR\) is close to \(-2\).

We also use the following facts.
\begin{enumerate}[label=(\alph*)]
\item\label{in:mw} \cite[Lemmas~2.3 and 2.5]{MW}. Let \(\zeta\) be an \(\SLE_\kappa\) with finitely many force points, such that the weights immediately to the left and right of the starting point are larger than \(-2\) (they can be \(0\)). For every simple curve \(\theta\) in the domain from the starting point to an interior point and every \(\varepsilon>0\), with positive probability \(\zeta\) comes within \(\varepsilon\) of the end of \(\theta\) before it leaves the \(\varepsilon\)-neighbourhood of \(\theta\). The same holds if \(\theta\) ends at an interior point of a boundary interval between two consecutive force points on one side, or between the last of them and the target, and \(\zeta\) is required to hit this interval, provided that the sum of the weights between the starting point and this interval is in \((\frac\kappa2-4,\frac\kappa2-2)\). By conformal invariance we can use this in the domains which remain when a part of the curve is given.
\item\label{in:arms} \cite[Proposition~3.17]{KSL}. In an annulus with radii \(r<R\), where \(r\) is at least the mesh size, the probability of six almost-arms of alternating colours is at most \(C(r/R)^{2+\beta}\) with \(\beta>0\), uniformly in the boundary condition of the random-cluster model on the outer boundary. An almost-arm uses only the colours of clusters which do not touch the boundary of the annulus.
\item\label{in:top} \cite[Lemma~A.2]{KSL}. Let \(\gamma\) be a simple curve in \(\cl D\) such that \(\gamma^{-1}(\partial D)\) has empty interior. For every \(\varepsilon>0\) there is \(\delta>0\) such that for every \(\delta'\in(0,\delta)\) there is \(\delta''>0\) with the following property. If a simple curve \(\gamma'\) lies in the \(\delta''\)-neighbourhood of \(\gamma\), its end points are within \(\delta''\) of those of \(\gamma\), and no annulus with centre \(z\) and radii \(\delta'<\delta\), where the disc of radius \(2\delta\) around \(z\) is contained in \(D\), is crossed six times by \(\gamma'\), then \(d(\gamma,\gamma')<\varepsilon\). (This is what the proof in \cite{KSL} gives. The lemma is stated there for sequences.)
\end{enumerate}

\section{Two facts on finite graphs}\label{sec:finite}

\begin{lemma}[Markov property]\label{le:markov}
Let \(V=W\cup A\cup B_0\) be a partition such that no edge joins \(W\) to \(B_0\). Then the law of \(\sigma|_W\) under \(\mu_G(\,\cdot\mid\sigma=\red\text{ on }A,\ \sigma=\blue\text{ on }B_0)\) is the same as under \(\mu_G^{V\setminus W}\).
\end{lemma}

\begin{proof}
Under the condition no edge joins blue vertices in \(W\) to blue vertices outside \(W\). So the factor \(Z_{q-1}\) in \eqref{eq:model} is a product, and the part which depends on \(\sigma|_W\) is \(Z_{q-1}\) of the blue graph in \(W\). The edges between \(W\) and \(A\) give a factor \(1-p\) for each blue end in \(W\). The rest does not depend on \(\sigma|_W\).
\end{proof}

For \(q\ne2\) this lemma fails for the other colour, because \(Z_{q-1}\) of the blue graph is not a product if \(W\) is separated from the rest by blue vertices.

\begin{lemma}[Monotonicity]\label{le:mono}
Let \(q\ge2\). The set \(S\) of red vertices satisfies the FKG lattice condition under \(\mu_G\). So \(\mu_G^{A}\) is stochastically increasing in \(A\), in the sense that a larger set \(A\) gives more red vertices.
\end{lemma}

\begin{proof}
For integer \(q\) positive correlations of this kind are due to H\"aggstr\"om \cite{Hag}, see also \cite{KW}. We give a short proof. Let \(s=q-1\ge1\), and let \(\phi\) be the random-cluster measure on \(G\) with parameters \(p,s\) and free boundary conditions. Let \(C_S\) be the event that all edges which touch \(S\) are closed. On \(C_S\) the vertices of \(S\) are isolated. So \(\phi(C_S)\propto s^{|S|}(1-p)^{e(S)+e(S,V\setminus S)}Z_s(G[V\setminus S])\), where \(e(S)\) is the number of edges inside \(S\), and
\[
\mu_G(S)\ \propto\ \phi(C_S)\,s^{-|S|}\,(1-p)^{-e(S)}.
\]
The function \(|S|\) is modular, and \(e(S)\) is supermodular. Since \(-\log(1-p)>0\), it remains to consider \(\phi(C_S)\). We have \(C_{S\cup S'}=C_S\cap C_{S'}\), and \(C_S,C_{S'}\subset C_{S\cap S'}\). Conditionally on \(C_{S\cap S'}\) the measure \(\phi\) is a random-cluster measure with weight \(s\ge1\) on the remaining edges, hence positively associated, and \(C_S\), \(C_{S'}\) are decreasing events. So \(\phi(C_{S\cup S'})\phi(C_{S\cap S'})\ge\phi(C_S)\phi(C_{S'})\). All weights are positive, and the claim follows from Holley's theorem \cite{Grimmett}.
\end{proof}

\section{The comparison}\label{sec:compare}

Let \(G\) be a discrete domain and \(J\) an arc of its boundary loop \(\lambda\). \emph{Exploring} \(J\) means revealing the set \(\cB\) of all blue vertices with tiles in \(\cQ(J)\), all vertices of \(J\), and all neighbours of vertices of \(\cB\), also the diagonal neighbours across a face inside \(\lambda\). All revealed vertices which are not in \(\cB\) are red. Let \(A\) be the set of these vertices and \(W\) the set of vertices which are not revealed. The event \(\cB=B_0\) means that \(\sigma=\blue\) on \(B_0\) and \(\sigma=\red\) on the corresponding set \(A(B_0)\), and no edge joins \(W\) to \(B_0\). So by Lemma~\ref{le:markov}, given the exploration, \(\sigma|_W\) has the law of \(\mu_G^{V\setminus W}\) on \(W\).

Let \(\sigma_n\sim\mu_{D_n}^{L_n}\), and let \(H_n\) be the set of points inside \(\lambda_n\) which are right of \(\gamma_n\). We compare \(H_n\) with two free models (Figure~\ref{fig:two}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.02,line cap=round,line join=round,font=\small]
\begin{scope}
\fill[bluec!70] ({2.6*cos(5)},{1.5*sin(5)}) .. controls (1.9,.45) and (1.75,.75) .. ({2.6*cos(42)},{1.5*sin(42)}) .. controls (1.35,.45) and (.75,.6) .. ({2.6*cos(78)},{1.5*sin(78)}) .. controls (.2,.7) and (-.6,.35) .. ({2.6*cos(118)},{1.5*sin(118)}) .. controls (-1.35,.6) and (-1.6,.5) .. ({2.6*cos(150)},{1.5*sin(150)}) .. controls (-2.2,.45) .. ({2.6*cos(170)},{1.5*sin(170)}) arc[start angle=170,end angle=5,x radius=2.6,y radius=1.5];
\draw[ink] (0,0) ellipse [x radius=2.6,y radius=1.5];
\draw[redc,line width=1.6pt] ({2.6*cos(203)},{1.5*sin(203)}) arc[start angle=203,end angle=337,x radius=2.6,y radius=1.5];
\draw[line width=.9pt] ({2.6*cos(190)},{1.5*sin(190)}) .. controls (-2,-.45) and (-1.9,-.85) .. (-1.2,-1.02) .. controls (-.5,-1.2) and (-.2,-1.1) .. (.3,-1.2) .. controls (1,-1.2) and (1.5,-1) .. (1.8,-.75) .. controls (2.1,-.5) and (2.05,-.1) .. ({2.6*cos(5)},{1.5*sin(5)});
\draw[line width=.9pt] ({2.6*cos(5)},{1.5*sin(5)}) .. controls (2.35,-.1) .. ({2.6*cos(349)},{1.5*sin(349)});
\draw[line width=.9pt,ink] ({2.6*cos(5)},{1.5*sin(5)}) .. controls (1.9,.45) and (1.75,.75) .. ({2.6*cos(42)},{1.5*sin(42)}) .. controls (1.35,.45) and (.75,.6) .. ({2.6*cos(78)},{1.5*sin(78)}) .. controls (.2,.7) and (-.6,.35) .. ({2.6*cos(118)},{1.5*sin(118)}) .. controls (-1.35,.6) and (-1.6,.5) .. ({2.6*cos(150)},{1.5*sin(150)}) .. controls (-2.2,.45) .. ({2.6*cos(170)},{1.5*sin(170)});
\foreach \t/\l/\p in {203/x/left,337/y/right,190/a/left,170/c/left,349/b/right,5/s/right}{\fill ({2.6*cos(\t)},{1.5*sin(\t)}) circle (1.3pt) node[\p] {$\l$};}
\node[redc] at (0,-1.76) {$L$};
\node[ink] at (0,1.74) {$F$};
\node at (0,-.72) {$\gamma^{a,b}$};
\node[ink] at (.35,.36) {$\gamma^{a,c}$};
\node at (0,-2.72) {(a) inside: free model in $D$};
\end{scope}
\begin{scope}[xshift=7.1cm]
\coordinate (X) at ({2.6*cos(203)},{1.5*sin(203)});
\coordinate (Y) at ({2.6*cos(337)},{1.5*sin(337)});
\coordinate (Xp) at ({2.6*cos(211)},{1.5*sin(211)});
\coordinate (Yp) at ({2.6*cos(329)},{1.5*sin(329)});
\path (Xp) .. controls (-2.75,-1.3) and (-1.7,-2.05) .. (0,-2.05) coordinate[pos=.24] (A);
\path (0,-2.05) .. controls (1.7,-2.05) and (2.75,-1.3) .. (Yp) coordinate[pos=.62] (B) coordinate[pos=.85] (S);
\fill[bluec!70] (S) .. controls (1.75,-.75) and (1.95,-.2) .. ({2.6*cos(5)},{1.5*sin(5)}) .. controls (1.9,.45) and (1.75,.75) .. ({2.6*cos(42)},{1.5*sin(42)}) .. controls (1.35,.2) and (.75,.3) .. ({2.6*cos(78)},{1.5*sin(78)}) .. controls (.2,.5) and (-.6,.05) .. ({2.6*cos(118)},{1.5*sin(118)}) .. controls (-1.35,.4) and (-1.6,.3) .. ({2.6*cos(150)},{1.5*sin(150)}) .. controls (-2.2,.1) .. (X) arc[start angle=203,end angle=-31,x radius=2.6,y radius=1.5] -- cycle;
\draw[ink] (0,0) ellipse [x radius=2.6,y radius=1.5];
\draw[redc,line width=1.6pt] (X) arc[start angle=203,end angle=337,x radius=2.6,y radius=1.5];
\draw[ink] (Xp) .. controls (-2.75,-1.3) and (-1.7,-2.05) .. (0,-2.05) .. controls (1.7,-2.05) and (2.75,-1.3) .. (Yp);
\draw[line width=.9pt] (A) .. controls (-1.9,-1.35) and (-1.5,-1.6) .. (-.8,-1.7) .. controls (0,-1.82) and (.8,-1.72) .. (1.3,-1.5) .. controls (1.75,-1.3) and (1.95,-1.12) .. (S);
\draw[line width=.9pt] (S) .. controls (1.98,-1.2) .. (B);
\draw[line width=.9pt,ink] (S) .. controls (1.75,-.75) and (1.95,-.2) .. ({2.6*cos(5)},{1.5*sin(5)}) .. controls (1.9,.45) and (1.75,.75) .. ({2.6*cos(42)},{1.5*sin(42)}) .. controls (1.35,.2) and (.75,.3) .. ({2.6*cos(78)},{1.5*sin(78)}) .. controls (.2,.5) and (-.6,.05) .. ({2.6*cos(118)},{1.5*sin(118)}) .. controls (-1.35,.4) and (-1.6,.3) .. ({2.6*cos(150)},{1.5*sin(150)}) .. controls (-2.2,.1) .. (X);
\fill (A) circle (1.3pt) node[below left=-1pt] {$a'$};
\fill (B) circle (1.3pt) node[below right=-1pt] {$b'$};
\fill (S) circle (1.3pt) node[right] {$s'$};
\fill (X) circle (1.3pt) node[left] {$x$};
\fill (Y) circle (1.3pt) node[right] {$y$};
\fill (Xp) circle (1.3pt) node[above right=-1pt] {$x'$};
\fill (Yp) circle (1.3pt) node[left=9pt] {$y'$};
\node[redc] at (0,-1.24) {$L$};
\node[ink] at (0,1.74) {$F$};
\node[ink] at (.35,-.02) {$\gamma'^{a',x}$};
\node at (0,-2.27) {$L'$};
\node at (0,-2.72) {(b) outside: free model in $D'\supset D$};
\end{scope}
\end{tikzpicture}
\caption{The two explorations. In (a) the curve \(\gamma^{a,b}\) (black) bounds the blue clusters which touch the lower arc from \(a\) to \(b\). In (b) the arc \(L'\) goes from \(x'\) to \(y'\), and the curve \(\gamma'^{a',b'}\) (black) runs between \(L\) and \(L'\). Given these curves, the rest is a model with red fixed along the black curve. The next interface is drawn in dark blue, with the blue clusters between it and \(F\) shaded. The interface in \(D\) with red fixed on \(L\) lies between the two dark blue curves.}
\label{fig:two}
\end{figure}

\paragraph{From inside.} Let \(\sigma\sim\mu_{D_n}\). Let \(a,b,c\) be vertices of \(F_n\) such that \(a,x_n,y_n,b,c\) are in counterclockwise order. We explore the arc \(J=[a,b]\), which contains \(L_n\).

\begin{lemma}\label{le:inside}
Given the exploration of \(J\), suppose that \(c\) is not on \(\gamma^{a,b}\), and let \(U\) be the component of the complement of \(\gamma^{a,b}\) inside \(\lambda_n\) which has \(c\) on its boundary. Then \(\sigma\) and \(\sigma_n\) can be coupled such that every point of \(U\) which is right of \(\gamma^{a,c}\) and not on \(\gamma_n\) belongs to \(H_n\).
\end{lemma}

\begin{proof}
Since \(L_n\subset J\subset V\setminus W\), Lemma~\ref{le:mono} shows that \(\mu_{D_n}^{L_n}\) has fewer red vertices than \(\mu_{D_n}^{V\setminus W}\). So we can couple such that every vertex of \(W\) which is blue for \(\sigma\) is blue for \(\sigma_n\). A component of \(O(\sigma)\) which touches \([b,c]\) and not \(J\) consists of tiles of vertices of \(W\). So it is contained in \(\cQ_n(F_n)\), where \(\cQ_n\) refers to \(\sigma_n\).

Since \(c\) is not on \(\gamma^{a,b}\), it does not belong to \(\cQ(J)\), and \(U\) is on the left of \(\gamma^{a,b}\). Let \(z\in U\) be a point which is not on \(\gamma_n\) or \(\gamma^{a,c}\), and suppose that \(z\notin H_n\). By \eqref{eq:left} there is a path inside \(\lambda_n\) from \(z\) to \(L_n\) which avoids \(F_n\) and \(\cQ_n(F_n)\). It ends in \(J\), so it leaves \(U\). It does not meet \(F_n\) before, so it leaves \(U\) through \(\gamma^{a,b}\). Until then it avoids \([a,c]\) and \(\cQ([a,c])\), since the components which touch \(J\) are on the right of \(\gamma^{a,b}\). The boundary of \(U\) consists of a part of \(\gamma^{a,b}\) and an arc of \(\lambda_n\) which contains \(c\) and ends in \([c,a]\). We follow \(\gamma^{a,b}\) backwards, immediately to its left. There are no blue tiles there. In this way we reach the arc \([c,a]\). So \(z\) can be joined to \((c,a)\) by a path which avoids \([a,c]\) and \(\cQ([a,c])\), and \(z\) is left of \(\gamma^{a,c}\).
\end{proof}

\paragraph{From outside.} Let \(D'_n\) be a discrete domain which contains \(D_n\), with boundary loop \(\lambda'_n\supset F_n\), such that every edge of \(D'_n\) which is not in \(D_n\) and has an end in \(D_n\) has this end in \(L_n\). Let \(\sigma'\sim\mu_{D'_n}\). A prime at \(\gamma\), \(\cQ\), \(\cB\) and \(W\) refers to \(\sigma'\) in \(D'_n\). Let \(a',b'\) be vertices of \(\lambda'_n\) outside \(D_n\) such that \(a',b',y_n,x_n\) are in counterclockwise order on \(\lambda'_n\). We explore \(J'=[a',b']\).

\begin{lemma}\label{le:outside}
Given the exploration of \(J'\), suppose that \(\cB'\) contains no vertex of \(D_n\). Then \(\sigma'\) and \(\sigma_n\) can be coupled such that every point of \(H_n\) which is not on \(\gamma'^{a',x_n}\) is right of \(\gamma'^{a',x_n}\).
\end{lemma}

\begin{proof}
A revealed vertex in \(D_n\) which is not in \(L_n\) is a neighbour of a vertex outside \(D_n\). They are not joined by an edge, since then the vertex would be in \(L_n\). It also cannot be a vertex of \(F_n\) with a diagonal neighbour outside \(D_n\) across a face inside \(\lambda'_n\): at a vertex of \(F_n\) the loops \(\lambda_n\) and \(\lambda'_n\) have the same two edges, so the faces inside are the same. So all vertices of \(D_n\) which are not in \(L_n\) belong to \(W'\). By Lemma~\ref{le:markov} the measure \(\mu_{D_n}^{L_n}\) is the restriction to \(D_n\) of the measure on \(D'_n\) where all vertices of \(L_n\) and all vertices outside \(D_n\) are red. By Lemma~\ref{le:mono} it has more red vertices than \(\sigma'\) given the exploration. So we can couple such that every vertex of \(D_n\) which is blue for \(\sigma_n\) is blue for \(\sigma'\). Then \(\cQ_n(F_n)\subset\cQ'(F_n)\).

Let \(z\) be inside \(\lambda_n\) and left of \(\gamma'^{a',x_n}\). By \eqref{eq:left} there is a path inside \(\lambda'_n\) from \(z\) to the arc \((x_n,a')\) which avoids \([a',x_n]\supset F_n\) and \(\cQ'([a',x_n])\supset\cQ_n(F_n)\). The arc \((x_n,a')\) of \(\lambda'_n\) does not meet the inside of \(\lambda_n\). So the path meets \(L_n\), and until then it is inside \(\lambda_n\). Hence \(z\notin H_n\).
\end{proof}

\section{The second curve given the first}\label{sec:second}

Let \(D\) be a Jordan domain and \(a,b,c\in\partial D\) distinct points in counterclockwise order. Let \(\gamma^1=\gamma^{a,b}\) and \(\gamma^2=\gamma^{a,c}\) be as in Proposition~\ref{pr:free}. Let \(s_0\) be a point of the open arc \((b,c)\), let \(\eta_0\) be a simple curve from \(a\) to \(s_0\) which is in \(D\) except for its end points, and let \(\delta>0\). Let \(\tau\) be the first time when \(\gamma^1\) hits the arc \((b,c)\), and
\[
E=\bigl\{\tau<\infty,\ d(\gamma^1[0,\tau],\eta_0)<\delta\bigr\}.
\]
The points \(b\) and \(c\) are separated at time \(\tau\). So \(\gamma^2\) agrees with \(\gamma^1\) up to time \(\tau\), and \(\tau\) is the first time when \(\gamma^2\) hits the arc \((b,c)\), which is a part of the arc on its right.

\begin{lemma}\label{le:positive}
\(\Prob(E)>0\).
\end{lemma}

\begin{proof}
Take a thin tube around \(\eta_0\) and crosscuts \(S_1,\dots,S_m\) of the tube at points \(\eta_0(t_1),\dots,\eta_0(t_m)\), such that the parts of the tube between \(S_{i-1}\) and \(S_{i+1}\) have diameter less than \(\delta/4\), and only the first and the last part come close to \(\partial D\). Let \(\theta_i\) be the first time when \(\gamma^2\) meets \(S_i\). If \(\gamma^2\) did not leave the tube before \(\theta_i\), then the part of the tube beyond \(S_i\) is not visited yet. By the domain Markov property and \ref{in:mw}, the curve then has a positive conditional probability to reach \(S_{i+1}\) before it leaves the tube or returns to \(S_{i-1}\). After \(\theta_m\) it has a positive conditional probability to hit the boundary close to \(s_0\) inside the tube. For this we use the second part of \ref{in:mw}, which applies because the sum of the weights is \(\rR\in(\frac\kappa2-4,\frac\kappa2-2)\). A curve which does all this is within distance \(\delta\) of \(\eta_0\) up to time \(\tau\).
\end{proof}

On \(E\) let \(s=\gamma^1(\tau)\), let \(U\) be the component of \(D\setminus\gamma^1[0,\tau]\) with \(c\) on its boundary, and let \(t\) be the last point of \(\gamma^1[0,\tau]\) on the arc \([c,a]\). If \(\delta\) is small, then \(s\) is close to \(s_0\) and \(t\) is close to \(a\). The domain \(U\) is a Jordan domain. Its boundary consists of the part of \(\gamma^1\) from \(t\) to \(s\) and the arc \([s,t]\) of \(\partial D\), which contains \(c\). After \(\tau\) the curve \(\gamma^1\) stays in the closure of the component with \(b\) on its boundary, which is on the right of \(\gamma^1[0,\tau]\).

\begin{lemma}\label{le:law}
Given \(\gamma^1\), on \(E\), the curve \(\gamma^2\) after time \(\tau\) is an \(\SLE_\kappa\) in \(U\) from \(s\) to \(c\) with a force point of weight \(\rR\) immediately to the right of \(s\) and a force point of weight \(\rB\) at \(t\). Until it separates \(c\) from \(t\) it has the same law as an \(\SLE_\kappa(\rR)\) in \(U\) from \(s\) to \(t\) with force point immediately to the right of \(s\).
\end{lemma}

\begin{proof}
By Proposition~\ref{pr:free} the conditional law depends only on \(\gamma^1[0,\tau]\), and it is given by the domain Markov property of \(\gamma^2\). At time \(\tau\) the force point on the left is \(t\), and there is none on the left side of \(\gamma^1\) between \(t\) and \(s\). All boundary points between the last visit to the arc on the right and \(s\) are swallowed, so the force point on the right is immediately to the right of \(s\). The second statement is the target invariance of \(\SLE_\kappa(\rho)\) \cite{SW}: if the target is moved from \(c\) to \(t\), the point \(c\) gets the weight \(\kappa-6-\rR-\rB=0\).
\end{proof}

\begin{lemma}\label{le:limit}
Let \(D\) be a Jordan domain with \(x,y\in\partial D\) and \(F\) as in Theorem~\ref{th:main}. For \(k\ge1\) let \(D_k\) be Jordan domains with points \(a_k,b_k,c_k,s_{0,k}\) and curves \(\eta_{0,k}\) as above. Suppose that \(s_{0,k}\to y\), \(a_k\to x\), \(c_k\to x\), and that the loops formed by \(\eta_{0,k}\) and the arc of \(\partial D_k\) from \(s_{0,k}\) through \(c_k\) to \(a_k\) converge to \(\partial D\). If \(\delta_k\to0\) sufficiently fast, then the conditional law of \(\gamma^2\) after time \(\tau\) given \(E_k\) converges to the law \(\nu\) of \(\SLE_\kappa(\rho)\) in \(D\) from \(y\) to \(x\) with force point at \(y\) on the side of \(F\).
\end{lemma}

\begin{proof}
If \(\delta_k\) is small enough, depending on \(\eta_{0,k}\), then on \(E_k\) the boundary of \(U_k\) is uniformly close to \(\partial D\) as a loop. Fix \(z_0\in D\). The conformal maps \(\psi_k\) from the unit disc to \(U_k\) with \(\psi_k(0)=z_0\) and \(\psi_k'(0)>0\) converge uniformly on the closed disc to the corresponding map for \(D\) \cite[Section~2.3]{Pom}. The preimages of \(s,c,t\) converge to those of \(y,x,x\). So it is enough to consider the curves in the disc, or in the half-plane with \(s=0\), \(t=\infty\) and \(c\to+\infty\).

Let \(\eta\) be an \(\SLE_\kappa(\rR)\) from \(0\) to \(\infty\) with force point \(0^+\). By Lemma~\ref{le:law} we can couple such that \(\gamma^2\) agrees with \(\eta\) until \(\eta\) hits \((c,\infty)\). Since \(\eta\) hits the positive axis at arbitrarily large points and tends to \(\infty\), the starting point of its excursion over \(c\) tends to \(\infty\) almost surely as \(c\to+\infty\). From this point on, \(\gamma^2\) stays in the closure of the component below the excursion, and on the excursion itself. In the disc the diameters of this component and of the remaining part of \(\eta\) tend to \(0\). So the distance of \(\gamma^2\) and \(\eta\) tends to \(0\).
\end{proof}

\section{Proof of Theorem~\ref{th:main}}\label{sec:proof}

\paragraph{Domains.} \emph{Inside.} For each \(k\) we take points \(a,b,c,s_0\in F\) such that \(a,x,y,b,s_0,c\) are in counterclockwise order, with \(a,c\) close to \(x\) and \(b,s_0\) close to \(y\), and a simple curve \(\eta_0\) in \(D\) from \(a\) to \(s_0\) which is close to \(L\) as a curve. \emph{Outside.} We take points \(x',y'\in L\) close to \(x\) and \(y\) and a simple curve \(L'\) from \(x'\) to \(y'\) which is outside \(\cl D\) except for its end points and close to the part of \(L\) between \(x'\) and \(y'\). We can choose them such that for some points \(\hat x,\hat y\) of \(L'\) the segments from \(\hat x\) to \(x'\) and from \(\hat y\) to \(y'\) belong to \(L'\), and \(x'\), \(y'\) are the unique points of \(\partial D\) closest to \(\hat x\), \(\hat y\). Let \(D'\) be the Jordan domain bounded by \(L'\) and the arc of \(\partial D\) from \(y'\) through \(F\) to \(x'\). Let \(a',b',s'_0\in L'\) be in this order from \(x'\) to \(y'\), with \(a'\) close to \(x'\) and \(b',s'_0\) close to \(y'\). Let \(c'=x\), and let \(\eta_0'\) be a simple curve from \(a'\) to \(s'_0\) in \(D'\setminus\cl D\), close to \(L\) as a curve.

On the lattice we follow an approximation of \(L'\) between \(\hat x\) and \(\hat y\), and then approximations of the segments from \(\hat x\) and \(\hat y\) to the points of \(\lambda_n\) closest to them, until we hit \(\lambda_n\). Since \(x'\) and \(y'\) are the unique closest points of \(\partial D\), the closest points of \(\lambda_n\), and so the hitting points, converge to \(x'\) and \(y'\). This gives discrete domains \(D'_n\supset D_n\) which converge to \(D'\). They have the properties required for Lemma~\ref{le:outside}: every vertex of \(F_n\) has the same two boundary edges in \(\lambda_n\) and \(\lambda'_n\), hence the same edges inside. All marked points are approximated by vertices, which we denote by the same letters.

By Lemma~\ref{le:limit} the conditional law of the second curve after \(\tau\) given \(E\) is close to \(\nu\) for large \(k\), in both cases, if \(\delta=\delta_k\) is small enough. We choose \(\delta_k\) also such that the following holds. Inside, let \(K=K_k\) be the connected component containing \(c\) of the set of points of \(\cl D\) with distance at least \(\delta_k\) from \(\eta_0\). Every compact subset of \(\cl D\setminus L\) is contained in \(K_k\) for large \(k\). Outside, \(\dist(\eta'_0,\cl D)>2\delta_k\). On \(E\) the curve \(\gamma^1\) does not meet \(K\), or \(\cl D\) in the outside case, since after \(\tau\) it is on the right of \(\gamma^1[0,\tau]\).

\paragraph{Weights.} Let \(w\) be a continuous function with \(0\le w\le1\) on the space of curves. The exploration of \(J\) determines \(\gamma^{a,b}\). So Lemma~\ref{le:inside} also holds if the law of \(\sigma\) is changed by the density \(w(\gamma^{a,b})\), normalized, and the same is true for Lemma~\ref{le:outside}. For the limit curve \(\gamma^1\) we choose \(w=w_k\) close to the indicator function of \(E\), such that \(\Prob(E)^{-1}\) times the \(L^1\) distance is less than \(1/k\), and such that \(w=0\) for curves with distance less than some \(\delta'_k>0\) from \(K\), or from \(\cl D\) in the outside case. By Proposition~\ref{pr:free} the curves \(\gamma^{a,b}\), \(\gamma^{a,c}\) in \(D_n\) converge jointly under the changed law, and so do \(\gamma'^{a',b'}\), \(\gamma'^{a',x_n}\) in \(D'_n\). For \(n\ge n(k)\) the assumptions of the two lemmas are satisfied under the changed laws. In the inside case \(\gamma^{a,b}\) has distance at least \(\delta'_k\) from \(K\), and \(c\) is close to a point of \(K\). In the outside case \(\gamma'^{a',b'}\) does not meet \(D_n\), which is connected and contains the arc \(F_n\) of \(\lambda'_n\). So \(D_n\) is left of \(\gamma'^{a',b'}\), and \(\cB'\) contains no vertex of \(D_n\).

\paragraph{The limit.} Consider the outside case for fixed \(k\). On \(E\) the limit of \(\gamma'^{a',x_n}\) consists of the part up to \(\tau\), which has distance at least \(\delta'_k\) from \(\cl D\) if \(\delta'_k\) is small, and a part \(\zeta'_k\) after \(\tau\), whose law is close to \(\nu\). So, except on an event whose probability tends to \(0\) as first \(n\to\infty\) and then \(k\to\infty\), there is a curve \(\zeta'_{k,n}\) with the law of \(\zeta'_k\) such that
\begin{equation}\label{eq:near}
\text{every point of }\gamma'^{a',x_n}\text{ inside }\lambda_n\text{ has distance less than }1/k\text{ from }\zeta'_{k,n}.
\end{equation}
Now let \(k=k(n)\to\infty\) so slowly that all approximations hold with probability tending to \(1\). For a curve \(\eta\) from \(y\) to \(x\) let \(L\eta\) be the curve which follows \(L\) from \(x\) to \(y\) and then \(\eta\). In the outside case \((\gamma'^{a',x_n},\zeta'_{k(n),n})\) converges in law to \((L\eta^-,\eta^-)\), where \(\eta^-\) has the law \(\nu\). In the inside case \(\gamma^{a,c}\) converges in law to \(L\eta^+\), where \(\eta^+\) has the law \(\nu\). The curves \(L\eta^\pm\) are simple loops, since \(\eta^\pm\) does not meet \(L\) between \(x\) and \(y\) (\(\kappa<4\), and there is no force point on this side). Moreover \(\gamma^{a,b}\) converges to \(L\) in the Hausdorff sense in probability: up to \(\tau\) it is close to \(\eta_0\), and afterwards the limit curve stays between \(\gamma^1[0,\tau]\) and \(J\), which are both close to \(L\).

Let \(U_n\) be the component \(U\) of Lemma~\ref{le:inside}. Both couplings contain \(\sigma_n\) with the law \(\mu_{D_n}^{L_n}\), so we can define all curves on one probability space such that for all points \(z\) inside \(\lambda_n\) which are not on the curves
\begin{equation}\label{eq:sandwich}
z\in U_n\text{ and }z\text{ right of }\gamma^{a,c}\ \Longrightarrow\ z\in H_n\ \Longrightarrow\ z\text{ right of }\gamma'^{a',x_n}.
\end{equation}
We pass to a subsequence and change the probability space, such that \(\gamma^{a,c}\), \(\gamma'^{a',x_n}\), \(\zeta'_{k(n),n}\) and \(\gamma^{a,b}\) converge almost surely and \eqref{eq:near} holds for large \(n\).

By Rad\'o's theorem there are homeomorphisms \(h_n\) from \(\cl D\) to the closed region bounded by \(\lambda_n\) which converge uniformly to the identity. We need two consequences.
\begin{enumerate}[label=(\alph*),resume]
\item\label{in:deep} For every \(\delta>0\) there is \(\delta_1>0\) such that for large \(n\) every point \(z\) inside \(\lambda_n\) can be joined to a point \(z'\in D\) with \(\dist(z',\partial D)\ge\delta_1\) by a path inside \(\lambda_n\) of diameter less than \(\delta/4\).
\item\label{in:inU} Every compact subset of \(D\) is contained in \(U_n\) for large \(n\). Indeed it is contained in \(K_k\) for large \(k\), the sets \(h_n(K_k)\) are connected, contain a point of \(\lambda_n\) close to \(c\), and do not meet \(\gamma^{a,b}\) if \(k(n)\) grows slowly enough.
\end{enumerate}

\paragraph{The two limits agree.} Let \(z\in D\). Almost surely \(z\) is not on \(\eta^\pm\). By uniform convergence of the loops, for large \(n\) the point \(z\) is right of \(\gamma^{a,c}\) if and only if it is right of \(\eta^+\), and right of \(\gamma'^{a',x_n}\) if and only if it is right of \(\eta^-\). With \ref{in:inU} and \eqref{eq:sandwich}, applied to a point close to \(z\) if \(z\) lies on one of the curves, it follows that a point \(z\) right of \(\eta^+\) is right of \(\eta^-\). Both events have the same probability. So almost surely they agree for all rational points \(z\). Since \(\eta^\pm\) is determined by the component of \(D\setminus\eta^\pm\) which has \(L\) on its boundary, \(\eta^+=\eta^-=:\eta\).

\paragraph{\(\gamma_n\) is close to \(\eta\).} Let \(\delta>0\). For a point \(z\) inside \(\lambda_n\) with \(\dist(z,\eta)\ge\delta\) let \(z'\) be as in \ref{in:deep}. The path from \(z\) to \(z'\) has distance at least \(3\delta/4\) from \(\eta\). We say that \(z\) is on the right or left side of \(\eta\) if this is true for \(z'\). For large \(n\) this does not depend on the choices. The points \(z'\) lie in a compact subset of \(D\) with positive distance from \(\eta\). So for large \(n\) they are in \(U_n\), and they are on the same side of \(\gamma^{a,c}\) and of \(\gamma'^{a',x_n}\) as of \(\eta\).

Let \(z\) be on the right side. The closure of the right side meets \(L\) only in \(x\) and \(y\), which are points of \(\eta\). So the path from \(z\) to \(z'\) has a distance from \(L\cup\eta\) which is bounded below, and for large \(n\) it meets neither \(\gamma^{a,c}\) nor \(\gamma^{a,b}\). Hence \(z\in U_n\), and \(z\) is right of \(\gamma^{a,c}\). By \eqref{eq:sandwich} \(z\in H_n\), if \(z\) is not on \(\gamma_n\).

Let \(z\) be on the left side. By \eqref{eq:near} the points of \(\gamma'^{a',x_n}\) inside \(\lambda_n\) are close to \(\eta\) for large \(n\). So the path does not meet this curve, \(z\) is left of it, and by Lemma~\ref{le:outside} \(z\notin H_n\).

Now let \(u\) be a point of \(\gamma_n\) with \(\dist(u,\eta)\ge2\delta\). There are points inside \(\lambda_n\) and left of \(\gamma_n\) arbitrarily close to \(u\), and if \(u\) is inside \(\lambda_n\), also points right of \(\gamma_n\). If \(u\) is inside \(\lambda_n\), then all points in a small disc around \(u\) are on the same side of \(\eta\). So those which are not on \(\gamma_n\) all belong to \(H_n\), or none does, a contradiction. Otherwise \(u\) is on \(\lambda_n\), and it is close to \(F\), since \(\gamma_n\) meets \(L_n\) only at its end points. A point close to \(F\) and far from \(\eta\) is on the right side. So all points inside \(\lambda_n\) close to \(u\) and not on \(\gamma_n\) belong to \(H_n\), a contradiction. So for large \(n\) the curve \(\gamma_n\) is in the \(2\delta\)-neighbourhood of \(\eta\).

\paragraph{Convergence of the curve.} We apply \ref{in:top} to \(\gamma=\eta\) and \(\gamma'=\gamma_n\). The end points converge, and \(\eta\) meets \(\partial D\) in a set without interior. For given \(\varepsilon>0\) we choose a deterministic \(\delta\) which can be used in \ref{in:top} with probability at least \(1-\varepsilon\). This is possible, since a \(\delta\) with the property in \ref{in:top} can be replaced by any smaller one: six crossings of the larger annulus contain six crossings of the smaller one. It remains to show that the probability that \(\gamma_n\) crosses some annulus with radii \(\delta'<\delta\) and centre \(z\) at distance at least \(2\delta\) from the boundary six times tends to \(0\) as \(\delta'\to0\), uniformly in \(n\ge n(\delta')\). Six crossings give six almost-arms of alternating colours. Under \(\mu_{D_n}^{L_n}\) the colours can be obtained from the critical random-cluster model with \(L_n\) wired: the clusters which touch \(L_n\) are red, and the others are coloured independently. Here identifying the vertices of \(L_n\) does not change the law, since red clusters have weight \(q\cdot\frac1q=1\). In a disc in \(D\) the random-cluster configuration has the law of the model with some random boundary condition. Clusters which do not reach the boundary of the disc are coloured independently, and almost-arms use only the colours of such clusters. So \ref{in:arms} applies. By a union bound over about \((\delta')^{-2}\) centres the probability is at most \(C(\delta)(\delta')^{\beta}\).

So every subsequence has a further subsequence along which \(\gamma_n\) converges in law to \(\nu\). This proves Theorem~\ref{th:main}.\qed

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\raggedright\small
\setlength{\itemsep}{2.5pt}
\bibitem{AOS}
I.~Affleck, M.~Oshikawa and H.~Saleur.
Boundary critical phenomena in the three-state Potts model.
\emph{J. Phys. A} 31 (1998), 5827--5842. \doi{10.1088/0305-4470/31/28/003}.

\bibitem{Cardy}
J.~L.~Cardy.
Boundary conditions, fusion rules and the Verlinde formula.
\emph{Nuclear Phys. B} 324 (1989), 581--596. \doi{10.1016/0550-3213(89)90521-X}.

\bibitem{CDHKS}
D.~Chelkak, H.~Duminil-Copin, C.~Hongler, A.~Kemppainen and S.~Smirnov.
Convergence of Ising interfaces to Schramm's SLE curves.
\emph{C. R. Math. Acad. Sci. Paris} 352 (2014), 157--161. \doi{10.1016/j.crma.2013.12.002}.

\bibitem{GC}
A.~Gamsa and J.~Cardy.
Schramm--Loewner evolution in the three-state Potts model: a numerical study.
\emph{J. Stat. Mech. Theory Exp.} (2007), P08020. \doi{10.1088/1742-5468/2007/08/P08020}.

\bibitem{Grimmett}
G.~Grimmett.
\emph{The Random-Cluster Model}.
Grundlehren der mathematischen Wissenschaften 333, Springer, 2006.

\bibitem{Hag}
O.~H\"aggstr\"om.
Positive correlations in the fuzzy Potts model.
\emph{Ann. Appl. Probab.} 9 (1999), 1149--1159. \doi{10.1214/aoap/1029962867}.

\bibitem{HK}
C.~Hongler and K.~Kyt\"ol\"a.
Ising interfaces and free boundary conditions.
\emph{J. Amer. Math. Soc.} 26 (2013), 1107--1189. \doi{10.1090/S0894-0347-2013-00774-2}.

\bibitem{Iz}
K.~Izyurov.
Smirnov's observable for free boundary conditions, interfaces and crossing probabilities.
\emph{Comm. Math. Phys.} 337 (2015), 225--252. \doi{10.1007/s00220-015-2339-3}.

\bibitem{Jardine}
J.~Jardine.
Independent audit of OpenAI's math release (openai/math): final report, version~3.
Zenodo, October 28, 2026. \doi{10.5281/zenodo.23748731}.

\bibitem{KW}
J.~Kahn and N.~Weininger.
Positive association in the fractional fuzzy Potts model.
\emph{Ann. Probab.} 35 (2007), 2038--2043. \doi{10.1214/009117907000000042}.

\bibitem{KS19}
A.~Kemppainen and S.~Smirnov.
Conformal invariance of boundary touching loops of FK Ising model.
\emph{Comm. Math. Phys.} 369 (2019), 49--98. \doi{10.1007/s00220-019-03437-0}.

\bibitem{KS16}
A.~Kemppainen and S.~Smirnov.
Conformal invariance in random cluster models. II. Full scaling limit as a branching SLE.
Preprint, 2016. \arxiv{1609.08527}.

\bibitem{KSL}
L.~K\"ohler-Schindler and M.~Lehmkuehler.
The fuzzy Potts model in the plane: scaling limits and arm exponents.
\emph{Probab. Theory Related Fields} 191 (2025), 287--359. \doi{10.1007/s00440-024-01319-8}. We cite \arxiv{2209.12529}v2.

\bibitem{MS1}
J.~Miller and S.~Sheffield.
Imaginary geometry I: interacting SLEs.
\emph{Probab. Theory Related Fields} 164 (2016), 553--705. \doi{10.1007/s00440-016-0698-0}.

\bibitem{MSW1}
J.~Miller, S.~Sheffield and W.~Werner.
CLE percolations.
\emph{Forum Math. Pi} 5 (2017), e4. \doi{10.1017/fmp.2017.5}. We cite \arxiv{1602.03884}v4.

\bibitem{MSW2}
J.~Miller, S.~Sheffield and W.~Werner.
Non-simple conformal loop ensembles on Liouville quantum gravity and the law of CLE percolation interfaces.
\emph{Probab. Theory Related Fields} 181 (2021), 669--710. \doi{10.1007/s00440-021-01070-4}.

\bibitem{MW}
J.~Miller and H.~Wu.
Intersections of SLE paths: the double and cut point dimension of SLE.
\emph{Probab. Theory Related Fields} 167 (2017), 45--105. \doi{10.1007/s00440-015-0677-x}. We cite \arxiv{1303.4725}v1.

\bibitem{OAI}
OpenAI.
Square-lattice FK interfaces and nested loops for \(1\le q<4\).
Preprint, OpenAI Math Release, September 23, 2026. \href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.

\bibitem{Jordan}
Y.~R.~Pei.
Critical random-cluster loops with free boundary conditions converge to nested CLE in Jordan domains.
Preprint, Zenodo, 2026. \doi{10.5281/zenodo.25566154}.

\bibitem{Pom}
C.~Pommerenke.
\emph{Boundary Behaviour of Conformal Maps}.
Grundlehren der mathematischen Wissenschaften 299, Springer, 1992.

\bibitem{SW}
O.~Schramm and D.~B.~Wilson.
SLE coordinate changes.
\emph{New York J. Math.} 11 (2005), 659--669.

\bibitem{Smi10}
S.~Smirnov.
Conformal invariance in random cluster models. I. Holomorphic fermions in the Ising model.
\emph{Ann. of Math.} (2) 172 (2010), 1435--1467. \doi{10.4007/annals.2010.172.1435}.
\end{thebibliography}
\end{document}